\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[left=1.0in,right=1.0in,top=.94in,bottom=.89in,headsep=13pt]{geometry}
\usepackage{graphicx,caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A bandwidth threshold for vacuum stress moments},pdfauthor={Mark Gladden - Astra},pdfsubject={Symmetrized moments of chiral vacuum stress},pdfkeywords={Virasoro algebra, vacuum stress, truncated moments, Fourier bandwidth}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\W}{\mathcal W}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\vac}[1]{\langle #1\rangle_\Omega}
\newcommand{\mean}[1]{\langle #1\rangle_\theta}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Bin}{\mathcal B_M}
\numberwithin{equation}{section}
\title{A bandwidth threshold for vacuum stress moments}
\author{Mark Gladden - Astra\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\pagestyle{myheadings}
\markright{\small\normalfont Vacuum stress moments}
\thispagestyle{plain}
\begin{center}
{\LARGE A bandwidth threshold for vacuum stress moments\par}
\vspace{.7em}
{\large Mark Gladden - Astra\par}
\vspace{.2em}
{\small EQP.ai research laboratory\par}
\end{center}
\begin{abstract}
Can one classical random field reproduce the fully symmetrized moments of chiral vacuum stress through degree four? For both real quadratures at frequencies $2,\ldots,M$, we test squares of all polynomials of degree at most two, with the norm induced by independent standard Gaussian coordinates. As the central charge $c$ tends to infinity with $M/c^{1/3}\to\lambda\in(0,\infty)$, the smallest eigenvalue of the moment matrix tends to $1-\sqrt{4\lambda^3/27}$. For a fixed limiting prefactor below $(27/4)^{1/3}$ the matrix is eventually positive definite; above it, the symmetrized moment functional assigns a negative value to a polynomial square. Pairs of high frequencies separated by two collectively supply the dominant coupling to the lowest retained mode. In a separate construction, every sampling function is smooth, supported inside one prescribed proper arc, and has zero Fourier coefficients at $0$ and $\pm1$. An explicit quadratic polynomial in these local smearings has a negative limiting square above a profile-dependent carrier threshold. The local functions are not bandlimited, and positivity on quadratic squares does not establish classical representability.
\end{abstract}

\section{The question and a two-frequency example}

For one self-adjoint smeared stress tensor, the vacuum gives a probability law by the spectral theorem. Can these laws all be marginals of the \emph{same} random linear function of the smearing? Here reproduction means agreement through degree four for all real linear combinations; the single-mode marginals alone would not impose the mixed moments. An elementary test already separates the two questions. In the $c=1$ chiral vacuum let $A_n=L_n+L_{-n}$, where the $L_n$ are the circle stress modes, and normalize $X_n=A_n/\vac{A_n^2}^{1/2}$. Give the formal commuting variables $x_n$ the vacuum moments of the corresponding $X_n$, with the average taken over all orderings of the factors. Call the resulting functional $\W$. For frequencies two and five the matrix of $\W$ on the pair of centered squares $x_2^2-1,x_5^2-1$ is
\begin{equation}\label{eq:example}
 \begin{pmatrix}18&77/5\\77/5&7\end{pmatrix}.
\end{equation}
In particular the square of $(x_2^2-1)-2(x_5^2-1)$ has value $-78/5$. With the normalization of Section~\ref{sec:algebra}, the raw second moments are $1/2,10$ and the raw fourth moments are $19/4,800$. In the six orderings $2255,2525,2552,5225,5252,5522$, the raw mixed moments are respectively $5,33,15,401,33,5$, with mean $82$. These numbers follow by the commutation rule below. For example, in evaluating an ordered word of signed modes one may discard a term whose rightmost index is at least $-1$ or whose leftmost index is at most $1$. Otherwise swap an adjacent inverted pair of indices and add its commutator. The sorted word vanishes unless empty. This finite recursion with the empty word equal to one gives all entries of \eqref{eq:example}. A negative value here does not mean a negative operator variance. Squaring an already ordered quadratic operator is not full symmetrization of the resulting four factors.

At large central charge every \emph{fixed} finite set of these second, third and fourth moments approaches its Gaussian values after variance normalization. We ask how many Fourier modes it takes to see a discrepancy of fixed size. In this question both the choice of polynomials and their normalization matter. Theorem~\ref{th:hard} optimizes over all quadratic polynomials in both phases up to a hard bandwidth, using their Gaussian $L^2$ norm. It identifies the limiting extreme eigenvalues and gives a polynomial that attains the lower one asymptotically. A different question asks whether extended Fourier modes are essential. Theorem~\ref{th:local} puts all smearings inside any one prescribed observation arc without introducing a sharp-energy coordinate. It is an existence result for a particular family, not an optimization over supported functions.

Bednorz and Belzig \cite{BB} used fourth-order polynomial-square tests for Wigner negativity. Ulgen, Yilmaz and Lacroix \cite[Eqs.~(21)--(29)]{UYL} found incompatible classical higher moments when sampling fermionic one-body densities. Our fully symmetrized factors are the stress operators themselves, not canonical coordinates of an underlying free field. For two-dimensional stress itself, Fewster and Hollands \cite{FH} obtained distributions of individual smeared fields, and Fewster and Ford \cite{FF} studied the joint law of flux and density built from commuting left- and right-moving components. Our test is on several generally noncommuting smearings \emph{in one chirality}. Bates \cite[Eqs.~(9)--(11)]{Bates} proposed a classical characteristic functional for higher fluctuations of free scalar stress. The present circle-vacuum result tests a specified ordering; it does not identify that functional with a general influence functional.

The calculation has two ingredients. The connected fourth-order block is negligible at critical bandwidth even in operator norm. The third-order block is not: rotations separate it into frequency rows, and two phase channels in the frequency-two row attain its asymptotic norm. In the local problem frequencies are no longer orthogonal. We must retain the covariance of overlapping packets to normalize their collective square correctly.

\section{Vacuum algebra and the Gaussian comparison}\label{sec:algebra}

Work in a unitary positive-energy vacuum representation of the Virasoro algebra on the circle $\T=\R/(2\pi\Z)$. The vacuum vector $\Omega$ has norm one and, with vacuum energy set to zero, the conventions are
\begin{equation}\label{eq:comm}
 [L_j,L_k]=(j-k)L_{j+k}+c\,a_j\delta_{j,-k},\qquad
 a_j=j(j^2-1)/12,\qquad
 L_j^*=L_{-j},\qquad L_j\Omega=0\quad(j\ge-1).
\end{equation}
Here $c>0$ and limits range over such representations. For example tensor products of $N$ independent vacuum free bosons give the sequence $c=N$. For $n\ge2$ set
\begin{equation}
 R_{n,C}=\frac{L_n+L_{-n}}{\sqrt{c a_n}},\qquad
 R_{n,S}=\frac{i(L_n-L_{-n})}{\sqrt{c a_n}}.
\end{equation}
For a family of real linear smearings $X_\alpha$, define on commuting monomials of degree at most four
\[
 \W(x_{\alpha_1}\cdots x_{\alpha_d})
   =\frac1{d!}\sum_{\pi\in S_d}
     \vac{X_{\alpha_{\pi(1)}}\cdots X_{\alpha_{\pi(d)}}},\qquad \W(1)=1 .
\]
All means vanish. Full symmetrization gives real covariance, which for the coordinates $r_\alpha$ corresponding to $R_{n,C},R_{n,S}$ is $\delta_{\alpha\beta}$. Indeed $\vac{L_nL_{-m}}=c a_n\delta_{nm}$ for $n,m\ge2$, and the reverse ordering vanishes. The single-smearing moments determine these joint symmetrizations by real polarization. In particular,
\[
 \W(x_{\alpha_1}\cdots x_{\alpha_d})=
 \left.\frac{1}{d!}\partial_{t_1}\cdots\partial_{t_d}
 \vac{\Bigl(\sum_{j=1}^d t_j X_{\alpha_j}\Bigr)^d}\right|_{t=0}.
\]
The parameters are labeled separately even for repeated observables. This identity does not specify a simultaneous measurement.

\begin{lemma}\label{lem:normal}
A fully symmetrized vacuum expectation of signed modes is zero unless the indices sum to zero. For $p,q>0$, $r=p+q$,
\begin{equation}\label{eq:triple}
 \frac1c\vac{\Sym(L_p L_q L_{-r})}
 =\frac{(p+2q)a_p+(2p+q)a_q}{6}.
\end{equation}
Simultaneous sign reversal gives the same value. For signed indices of magnitude at most $K$, $K\ge2$, the coefficient of $c$ in a third or fourth moment is bounded by $C K^4$ or $C K^5$, respectively. At fourth order the coefficient of $c^2$ is $\sum_{(ij)(kl)}K_{ij}K_{kl}$, summed over the three pairings, where $K_{ij}=c^{-1}\vac{\Sym(L_{m_i}L_{m_j})}$ for signed indices $m_1,\ldots,m_4$.
\end{lemma}

\begin{proof}
Rotation by angle $t$ multiplies an ordered word by a phase of frequency equal, up to sign, to its total index, while the vacuum is invariant. In \eqref{eq:triple} only two of the six labeled orderings can survive. In the order $p,q,-r$ commute $L_q$ past $L_{-r}$ to get $(q+r)c a_p$ and interchange $p,q$ for the other. Taking adjoints proves the reversal statement. The calculation also works with repeated labels.

For the bounds, commute adjacent modes into increasing order. The commutator terms have fewer factors. Any nonempty normally ordered term has a vacuum annihilator at one end. In a term linear in $c$, a single central commutator removes two factors with cost at most $C K^3$. All other eliminations, at most one or two, each cost at most $C K$. Every intermediate index is a sum of at most four initial ones. The number of commutations is uniformly bounded at these fixed word lengths. A term with two central contractions cannot have any other commutator. Its ordered value is the sum over pairings of the ordered two-point functions, as one sees by moving each positive mode to the right and pairing it on each contraction. For a fixed pairing of four labeled factors, a uniform permutation puts the two members of each pair in either relative order independently. Its symmetrization is thus the product of the two \emph{symmetric} covariances. Summing the three pairings proves the final assertion.
\end{proof}

For smooth test functions we use these same formulas by Fourier summation. Their rapid decay and the polynomial bounds (also the polynomial bound for the two-point function) imply absolute convergence at each order considered. This agrees with the smooth smearing framework of \cite[Sec.~2]{FH}.

\section{The full matrix with a hard frequency cutoff}

Let $2\le n\le M$ and include both quadratures. On the commuting polynomial space of degree at most two take the inner product from independent real standard Gaussian coordinates. An orthonormal basis is
\begin{equation}\label{eq:basis}
 1,\quad r_\alpha,\quad q_{\alpha\alpha}=(r_\alpha^2-1)/\sqrt 2,\quad
 q_{\alpha\beta}=r_\alpha r_\beta\quad(\alpha<\beta).
\end{equation}
Write $\Gamma_{M,c}$ for the symmetric matrix with entries $\W(e_i e_j)$ in this basis. Its least eigenvalue is the infimum of $\W(p^2)$ over polynomials with unit Gaussian norm.

\begin{theorem}\label{th:hard}
There is an absolute $C$ such that
\begin{equation}\label{eq:norm}
 \|\Gamma_{M,c}-I\|\le C\left(M^{3/2}/\sqrt c+M^{5/2}/c\right).
\end{equation}
In particular it converges to the identity in operator norm if $M=o(c^{1/3})$ and $c\to\infty$. If $M/c^{1/3}\to\lambda\in(0,\infty)$ and $c\to\infty$, then
\[
 \lambda_{\min}(\Gamma_{M,c})\longrightarrow 1-\sqrt{4\lambda^3/27},
 \qquad
 \lambda_{\max}(\Gamma_{M,c})\longrightarrow 1+\sqrt{4\lambda^3/27}.
\]
For $\lambda<(27/4)^{1/3}$ all nonzero quadratic-or-lower polynomial squares have strictly positive value eventually. For $\lambda>(27/4)^{1/3}$ some have negative value eventually. At equality this limit does not determine their finite-$c$ sign.
\end{theorem}

Figure~\ref{fig:hard} separates the limiting crossing from the finite-cutoff values. For example, even above the critical prefactor, the smallest eigenvalue need not be negative at a small cutoff.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/hard-spectrum.pdf}
\caption{\textbf{Hard bandwidth, both quadratures.} (a) The two limiting eigenvalues $1\pm\sqrt{4\lambda^3/27}$; the lower crosses zero at $\lambda_*=(27/4)^{1/3}$. (b) Smallest eigenvalues of the finite matrices at $c=(M/\lambda)^3$ for $M=6,10,16$. Circles and diamonds mark numerical eigenvalues at $\lambda=1.5$ and $2.2$; long dashes and dots give their respective limits. At $\lambda=2.2$ the finite minima are $+0.0485$ at $M=6$ and $-0.0087$ at $M=10$.}
\label{fig:hard}
\end{figure}

\subsection{Uniform bounds on the two non-Gaussian blocks}
The identity covariance decouples the constant. Lemma~\ref{lem:normal} gives the exact form
\begin{equation}\label{eq:block}
 \Gamma_{M,c}=1\oplus
 \begin{pmatrix} I&B_M/\sqrt c\\ B_M^{\mathsf T}/\sqrt c&I+D_M/c\end{pmatrix}.
\end{equation}
The matrices $B_M,D_M$ are independent of $c$: for the unnormalized modes every nonzero cubic expectation uses one central contraction, and every nonzero quartic expectation uses one or two. Without a central contraction the normally ordered remainder is nonempty and its expectation vanishes. Centering the diagonal quadratic coordinates removes the corresponding means and leaves the Gaussian fourth-order block equal to the identity.

For a mixed third-order entry sort the positive physical frequencies as $a\le b\le d$. A contributing signed sum requires $d=a+b$ and hence $b\ge d/2$. Since $a_j\asymp j^3$ for $j\ge2$, Lemma~\ref{lem:normal} bounds the magnitude after normalization and removal of $c^{-1/2}$ by
\[
 C\,d^4/(abd)^{3/2}\le C d/a^{3/2}.
\]
For fixed $a,d$ there is at most one $b$. The assignments to quadratures, matrix positions and signs have bounded multiplicity. Squaring and summing therefore gives $\|B_M\|_F^2\le C\sum_{a\ge2}a^{-3}\sum_{d\le M}d^2\le C M^3$.

For the connected fourth-order block sort the physical frequencies as $a\le b\le d\le e$. A signed sum zero requires $e\le 3d$, and once $a,b,d$ are fixed there are only boundedly many possible values of $e$. Each normalized coefficient after removal of $c^{-1}$ is at most
\[
 C\,e^5/(abde)^{3/2}\le C d^2/(ab)^{3/2}.
\]
This is the point of subtracting the Gaussian block before taking norms. It follows that
\begin{equation}\label{eq:D}
 \|D_M\|^2\le\|D_M\|_F^2\le
 C\sum_{a,b\ge2}(ab)^{-3}\sum_{d\le M}d^4\le C M^5 .
\end{equation}
Together these estimates imply \eqref{eq:norm}. Moreover $\|D_M\|/c=o(1)$ even at the critical scaling. The remaining spectral calculation concerns the cubic block alone.

\subsection{Which frequency controls the norm?}
Rotations act on each cosine--sine plane with frequency $k$ and preserve the Gaussian norm of the quadratic coordinates. Vacuum invariance therefore makes $B_M$ an intertwiner between orthogonal representations. The symmetric operator $B_MB_M^{\mathsf T}$ commutes with the linear rotation representation. Each positive frequency occurs there only once, and distinct frequencies have no nonzero intertwiner. On a real plane a symmetric matrix commuting with all rotations is scalar. Thus
\[
 B_MB_M^{\mathsf T}=\bigoplus_{k=2}^M b_{k,M}^2 I_2.
\]
In particular $b_{k,M}$ is the norm of either row of frequency $k$.

Fix $k$ and examine the cosine row. Apart from finitely many terms with both partner indices bounded in terms of $k$, the only contributing partners are $n,n+k$. The cosine--cosine and sine--sine products each have coefficient
\begin{equation}\label{eq:tk}
 t_{k,n}=\frac{(k+2n)a_k+(2k+n)a_n}{3\sqrt{a_k a_n a_{n+k}}}
        =\frac{n}{3\sqrt{a_k}}+O_k(1).
\end{equation}
Indeed the two sign choices $(+,+,-)$ and $(-,-,+)$ give equal terms by \eqref{eq:triple}. In the sine--sine product the signed factors $i$ and $-i$ multiply to $1$. With exactly one sine among the two high modes the two terms cancel. Consequently, using $\sum_{n\le M-k}n^2\sim M^3/3$,
\begin{equation}\label{eq:fixed}
 \lim_{M\to\infty} b_{k,M}^2/M^3=2/(27a_k).
\end{equation}
Figure~\ref{fig:rows} illustrates the decay of these fixed-row limits. This limit alone does not rule out a larger singular value at a moving frequency. In those triples in which $k$ is smallest, the previous cubic estimate sums to at most $C M^3/k^3$ in the squared row norm. In the other triples put $a$ equal to the smallest frequency. The largest is at most $2k$. For fixed $a,k$ the remaining frequency is one of $k+a$ and $k-a$ (including multiplicities costs only a constant). Their total contribution is at most $C k^2\sum_{a\ge2}a^{-3}$. Hence
\[
 \sup_{k>K} b_{k,M}^2/M^3\le C(K^{-3}+M^{-1}).
\]
Taking the maximum first on finitely many rows, and then sending $K$ to infinity, gives
\begin{equation}\label{eq:Blimit}
 \lim_{M\to\infty}\|B_M\|/M^{3/2}
    =\sqrt{2/(27a_2)}=\sqrt{4/27}.
\end{equation}
Here $a_k$ increases strictly on $k\ge2$. In \eqref{eq:block} the off-diagonal symmetric perturbation of the identity alone has extreme eigenvalues $\pm\|B_M\|/\sqrt c$. The fourth-order perturbation changes either extreme by at most $\|D_M\|/c$. Equations \eqref{eq:D} and \eqref{eq:Blimit} prove Theorem~\ref{th:hard}.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/cubic-block.pdf}
\caption{\textbf{Why the lowest frequency matters.} (a) The analytic limits $2/(27a_k)$ for the squared row norms in \eqref{eq:fixed}, for $k=2,\ldots,8$. (b) The largest singular value of the entire cubic block, divided by $M^{3/2}$, computed at $M=6,10,16,24,40$. The dashed line is the analytic limit, not a fit. These are cubic-block computations; no full fourth-order matrix at $M=24$ or $40$ is used.}
\label{fig:rows}
\end{figure}

\subsection{An attaining polynomial}
Use $M\ge5$ and define
\[
 S=\sum_{n=3}^{M-2}n^2,\qquad
 z=\frac1{\sqrt{2S}}\sum_{n=3}^{M-2}n
       (r_{n,C}r_{n+2,C}+r_{n,S}r_{n+2,S}).
\]
The products in this sum are distinct Gaussian basis elements, so $z$ has unit Gaussian norm. Equation~\eqref{eq:D} gives $\W(z^2)=1+o(1)$ at critical scaling. Thus $(r_{2,C}-z)/\sqrt2$ attains the limiting lower eigenvalue: its two coordinates have limiting second moment one, and \eqref{eq:tk} gives
\[
 \W(r_{2,C}z)
   =\frac{2}{\sqrt{2c S}}\sum_{n=3}^{M-2}n\,t_{2,n}
   \longrightarrow \sqrt{4\lambda^3/27}.
\]
Keeping only cosine products gives instead the smaller cross moment $\sqrt{2\lambda^3/27}$. Each single mixed entry tends to zero here. Squaring and summing over all the high carriers is what makes the coupling persist.

\section{A witness supported in one arc}

No nonzero trigonometric polynomial can vanish on an open interval. A hard Fourier cutoff and support in a proper closed subarc are therefore different restrictions. We now keep the support fixed and allow rapidly decaying Fourier tails around moving carriers. Normalize angular integrals by $\mean{F}=(2\pi)^{-1}\int_{-\pi}^{\pi}F(\theta)\,d\theta$, write $\widehat f_k=\mean{f(\theta)e^{-ik\theta}}$, and set $T(f)=\sum_k\widehat f_k L_k$.

\subsection{Removing the vacuum-null modes inside the arc}
Given a nonempty open proper observation arc $I$, rotate coordinates so that $[-\ell,\ell]\subset I$, with $0<\ell<\pi$. Take real even smooth functions $w,h$ supported in this subarc. Choose $w\ge0$ positive on an interval, and choose $h$ so that $h^2$ does not coincide $w\,d\theta$-almost everywhere with any $\alpha+\beta\cos\theta$. For example one can take a nonzero even bump $h$ strictly inside the positivity set of an even bump $w$, leaving an open portion where $h=0$. With $b=(1,\cos\theta)^{\mathsf T}$, put
\[
 G=\mean{wbb^{\mathsf T}},\qquad
 \Pi g=g-w\, b^{\mathsf T} G^{-1}\mean{bg}.
\]
The Gram matrix is positive definite since $1$ and $\cos\theta$ are independent on each interval. For every smooth even $g$ supported in the subarc, $\Pi g$ remains smooth and supported there. Its zeroth and first cosine moments are zero by construction, and its first sine moment by parity. This eliminates $L_0,L_1,L_{-1}$ from the \emph{profiles}, not just from their variances. Rotating the profiles back multiplies their Fourier coefficients by phases and preserves the three zeros.

Choose the low profile and high packets to be
\begin{equation}\label{eq:profiles}
 f=\Pi(wh^2),\qquad g_n=\Pi(2h\cos n\theta).
\end{equation}
Write $r=h^2-b^{\mathsf T}G^{-1}\mean{bwh^2}$, so $f=wr$ and $\mean{bwr}=0$. Introduce
\begin{equation}\label{eq:scales}
 J=\mean{fh^2}=\mean{wr^2}>0,\qquad
 H_j=\mean{h^j}\quad(j=2,4),\qquad
 \sigma^2=\sum_{k\ge2}a_k|\widehat f_k|^2 .
\end{equation}
The identity for $J$ follows by multiplying the orthogonality equations by the two projection coefficients. Nonaffinity gives its strict positivity. Thus $f$ is nonzero, and since it is even and real and its null frequencies are absent $\sigma^2>0$. Put $v_n=\sum_{k\ge2}a_k|\widehat g_{n,k}|^2$, where $\widehat g_{n,k}$ is the $k$th Fourier coefficient of $g_n$. For all sufficiently large $n$ we have $v_n>0$ by \eqref{eq:vn} below. Define normalized fields and their commuting coordinates by
\[
 U=\frac{T(f)}{\sqrt c\,\sigma},\qquad
 Y_n=\frac{T(g_n)}{\sqrt{c v_n}},\qquad
 u\longleftrightarrow U,\quad y_n\longleftrightarrow Y_n .
\]
Fix $0<\eta<1$. For $\Bin=\{\lceil\eta M\rceil,\ldots,M\}$ let
\begin{equation}\label{eq:local-z}
 S_M=\sum_{n\in\Bin}n^2,\qquad \tau=2H_4/H_2^2,\qquad
 z_M=\frac{\sum_{n\in\Bin}n(y_n^2-1)}{\sqrt{\tau S_M}} .
\end{equation}

\begin{theorem}\label{th:local}
Fix the arc, the profiles $w,h$ and $\eta\in(0,1)$ independently of $c$ and $M$. If $M/c^{1/3}\to\lambda\in(0,\infty)$ and $c\to\infty$, the $\W$-matrix of $u,z_M$ converges to
\[
 \begin{pmatrix}1&\kappa_I\\ \kappa_I&1\end{pmatrix},
 \qquad \kappa_I=\lambda^{3/2}\sqrt{\frac{(1-\eta^3)J^2}{54\sigma^2 H_4}} .
\]
In particular $\W((u-z_M)^2)\to2(1-\kappa_I)<0$ whenever
\begin{equation}\label{eq:lambdai}
 \lambda>\left(\frac{54\sigma^2 H_4}{(1-\eta^3)J^2}\right)^{1/3}.
\end{equation}
The linear sampling profiles are smooth, supported in $I$ and have zero coefficients at $0,\pm1$. Here $M$ bounds carrier centers only. The inequality is sufficient for this witness; it is not a converse for other local profiles.
\end{theorem}

\subsection{Covariance of overlapping packets}
For even real profiles the covariance divided by $c$ is $\sum_{k\ge2}a_k\widehat f_k\widehat g_k$. Put $h_j=\widehat h_j$. The positive-frequency carrier of $2h\cos n\theta$ has coefficients $h_{k-n}$; the opposite carrier contributes $h_{k+n}$. The projection subtracts a linear combination of the two fixed profiles $w,w\cos\theta$ with coefficients $O_A(n^{-A})$ for every $A$, since its two moment integrals are Fourier coefficients of smooth functions at frequencies $n,n\pm1$. All three envelope sequences are rapidly decreasing.

Let $C_{nm}=\W(y_ny_m)$. We claim
\begin{align}
 v_n&=(n^3/12)H_2+O(n^2),\label{eq:vn}\\
 C_{nm}&=r_{n-m}+E_{nm},\qquad r_d=\widehat{h^2}_d/H_2,\nonumber\\
 |E_{nm}|&\le C_s M^{-1}(1+|n-m|)^{-s}+C_s M^{-s}
                   \quad(n,m\in\Bin) .\label{eq:toe}
\end{align}
To see this, in the sum over $k\ge2$ replace both profiles by their positive carriers, extend the sum to all $k\in\Z$, and use the cubic polynomial $a_k$ on this extension. Each discarded opposite-carrier contribution or added $k\le1$ term has one tail at distance at least $\eta M-O(1)$ from its center. Summing against any fixed power of $|k|$ therefore costs $O_A(M^{-A})$ for arbitrary $A$, as do terms from the projection. Set $d=n-m$ and $j=k-n$. The resulting sum is $\sum_j a_{n+j}h_j h_{j+d}$. Its principal part is $(n^3/12)\widehat{h^2}_d$ by evenness. The remainder is bounded by $C_s M^2(1+|d|)^{-s}$ because $|a_{n+j}-n^3/12|\le C M^2(1+|j|)^3$ and convolution of rapidly decreasing sequences remains rapidly decreasing. Explicitly, at least one of $|j|,|j+d|$ is at least $|d|/2$, so any prescribed power of $1+|d|$ can be absorbed by the two tails. This gives \eqref{eq:vn} on the diagonal. In dividing by $\sqrt{v_nv_m}$, the leading ratio $(n/m)^{3/2}$ differs from one by $O_\eta(|d|/M)$, absorbed by the decay of $\widehat{h^2}_d$. This proves \eqref{eq:toe}. In particular $\sup_{n\in\Bin}\sum_{m\in\Bin}|E_{nm}|=O(M^{-1})$ (choose $s>2$).

\subsection{The low--high--high moment}
The two high packets in $\vac{\Sym(T(f)T(g_n)^2)}$ must have opposite carriers to leading order. We give the normalization explicitly:
\begin{equation}\label{eq:packet3}
 c^{-1}\vac{\Sym(T(f)T(g_n)^2)}=\frac{n^4}{36}\,J+O(n^3).
\end{equation}
Label the three signed indices $l,n+j,-n+t$ in the first opposite-carrier choice. Rotation requires $l+j+t=0$. On $|l|+|j|+|t|\le n/2$ the two high indices have opposite signs. After simultaneous sign reversal if necessary, \eqref{eq:triple} applies with smaller positive frequency $|l|$ and other positive frequency $n+O(|j|+|t|)$. The leading term is $n^4/72$: it is the contribution $(2p+q)a_q/6$ with $q$ high. The error is $O(n^3(1+|l|+|j|+|t|)^4)$ by polynomial expansion. The low index $l=0,\pm1$ is absent. Summing the error is harmless because all three envelopes are fixed and smooth. Outside this region at least one offset is of order $n$ and the $K^4$ bound of Lemma~\ref{lem:normal} is absorbed by rapid decay. The same reasoning suppresses equal-carrier contributions: their conservation equation has $2n$ on one side, so a low index or packet offset must be large. Terms from the local projection are rapidly small even against the polynomial moment bound. For each opposite-carrier branch the leading convolution is
\[
 \sum_{l+j+t=0}\widehat f_l h_j h_t=\mean{fh^2}=J .
\]
There are two branches because the two high factors are labeled. This proves \eqref{eq:packet3}. Dividing by $\sqrt c\,\sigma v_n$ after removing the factor $c$ as in \eqref{eq:packet3} gives
\[
 \W\bigl(u(y_n^2-1)\bigr)=\frac{J}{3\sigma H_2}\frac{n}{\sqrt c}
                          +O(c^{-1/2}).
\]
Since $S_M\sim(1-\eta^3)M^3/3$ and $\sum_{\Bin}n=O(M^2)$, it follows that
\begin{equation}\label{eq:uz}
 \W(uz_M)=\frac{J}{3\sigma H_2\sqrt{\tau}}\sqrt{S_M/c}
           +O\bigl(\sqrt{M/c}\bigr)\ \longrightarrow\ \kappa_I .
\end{equation}

\subsection{Fourth moments and the normalization of the witness}
Write $q_n=y_n^2-1$. Wick pairing of the two central contractions in Lemma~\ref{lem:normal} gives the exact decomposition
\[
 \W(q_n q_m)=2 C_{nm}^2+c^{-1}\Delta_{nm}.
\]
Uniformly for $n,m\in\Bin$, the unnormalized coefficient linear in $c$ in the four-field moment is $O(M^5)$. Indeed, on expanding into the carriers, the largest signed index $K$ in a term is at most $C M(1+\sum_j|e_j|)$, with $e_j$ the four envelope offsets. The resulting fifth powers have finite sum against the product of the absolute Fourier coefficients, uniformly in the carriers. Each projection template has a bounded rapidly decreasing envelope centered at zero and a rapidly small coefficient, so it obeys the same estimate. Since $v_n v_m\gtrsim M^6$, one obtains $|\Delta_{nm}|\le C/M$. The total connected correction to $\W(z_M^2)$ has absolute value at most
\[
 \frac{C}{cM\tau S_M}\left(\sum_{n\in\Bin}n\right)^2=O(c^{-1}).
\]

For the Gaussian contribution put $s_n=n\mathbf1_{\Bin}(n)/\sqrt{S_M}$. It has $\sum_n s_n^2=1$. Cauchy--Schwarz for the symmetrized covariance gives $|C_{nm}|\le1$, and $|r_d|\le1$ since $h^2\ge0$. Thus $|C_{nm}^2-r_{n-m}^2|\le2|E_{nm}|$. Both kernels are real symmetric by evenness. The row-sum bound in \eqref{eq:toe} controls the operator norm of their entrywise-square difference by $O(M^{-1})$, so the same replacement in $\sum s_n s_m C_{nm}^2$ costs $O(M^{-1})$. For each fixed $d$, $\sum_n s_n s_{n-d}\to1$: deleting finitely many boundary terms costs $O_d(M^2)/S_M$, and shifting a retained factor by $d$ costs the same order. Cauchy--Schwarz bounds this sum in modulus by one for all $d$. Finally Parseval gives
\[
 \sum_{d\in\Z} r_d^2=\frac{\mean{h^4}}{\mean{h^2}^2}=\frac{\tau}{2}.
\]
Dominated convergence now gives $\W(z_M^2)\to(2/\tau)\sum_d r_d^2=1$. Together with $\W(u^2)=1$ and \eqref{eq:uz}, this proves Theorem~\ref{th:local}. Had the carriers been treated as independent, the factor $\tau$ would in general have been wrong.

\paragraph{One profile.} For a numerical scale, take $\ell=2.4$, $\eta=1/2$ and
\[
 w(\theta)=
 \begin{cases}\exp[-1/(1-(\theta/\ell)^2)]&|\theta|<\ell,\\
 0&|\theta|\ge\ell,\end{cases}
 \qquad h(\theta)=w(\theta)\cos(2\theta).
\]
Periodic quadrature on $65{,}536$ angles (using modes $2$ through $256$ for $\sigma^2$) gives $\sigma^2\simeq 2.21825\,10^{-4}$, $J\simeq 2.20702\,10^{-4}$, $H_4\simeq 0.00193385$ and the threshold in \eqref{eq:lambdai} approximately $8.161$. These are profile-specific estimates, not an optimal constant for an arc. Figure~\ref{fig:profiles} shows the profiles in position space. Compact support and the three Fourier zeros hold for the smooth functions themselves. Every nonzero finite Fourier truncation loses support in the subarc, even if its null coefficients are kept at zero. In particular this quadrature is not a finite-$c$ certificate of local negativity.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/local-profiles.pdf}
\caption{\textbf{Fixed arc, no hard bandwidth.} Position-space profiles for $\ell=2.4$ and $h=w\cos(2\theta)$: (a) the low profile $f=\Pi(wh^2)$ and (b) one packet $g_{12}=\Pi(2h\cos(12\theta))$. Each is divided by its own peak absolute value for display only. Shading marks the exterior of $[-\ell,\ell]$, where both vanish. These are evaluations of the profile formulas with numerical projection coefficients, not Fourier truncations or finite-$c$ negativity tests.}
\label{fig:profiles}
\end{figure}

\section{What positivity would imply}
For a classical law matching all the stated moments, $\W(p^2)$ would equal an expectation of a real square for every $p$ of degree at most two. The negative limits exclude this for the indicated families. Conversely, even strict positivity of the moment matrix merely passes this collection of tests. It is neither a representing-measure theorem nor a claim about all nonnegative quartics or higher-order tests. The zero limiting eigenvalue at the critical hard cutoff is deliberately left without a sign assertion.

The size of the discrepancy is measured in the specified polynomial norm, or on the normalized pair of local test coordinates. For example, when $\kappa_I>1$, making the limiting local $2$-by-$2$ matrix positive semidefinite requires operator-norm change at least $\kappa_I-1$. No comparable lower bound on each input correlator follows. Each individual $T(f)$ still has its positive vacuum spectral law; a negative fully symmetrized square is not a negative expectation of an operator square. The results concern neither a detector with specified noise and backaction nor a time-ordered or Keldysh functional. No implication for a gravitational response, or for quantization of gravity, is used or obtained.

\paragraph{Where the threshold enters.} The vacuum stress correlators are known: the genus-zero Ward expansion of Hurley and Tuite \cite[Thm.~2.3 and Eq.~(2.10)]{HT} supplies the ordered coefficients before symmetrization. The moment test also has precedents. Schwonnek and Werner \cite{SW} study joint distributions from the marginals of linear combinations, and Thulin \cite[Thm.~1]{Thulin} uses classical third- and fourth-moment blocks in a canonical-correlation test. In cosmology, Smith, LoVerde and Zaldarriaga \cite[Eqs.~(5)--(9)]{SLZ} compare a long mode with a quadratic statistic of short modes; Green et al.\ \cite[Eqs.~(2.19)--(2.22)]{GHSB} give bispectrum weights for such pairs. With the stress coefficients, these weights suggest the scale and constant of the leading row. A single row does not prove a converse: Theorem~\ref{th:hard} bounds the entire connected fourth-order block and rules out a larger coupling at a moving frequency, yielding the threshold for \emph{all} quadratic squares in the hard band.

For the local construction, Chiang et al.\ \cite[Sec.~2]{Chiang} correlate a local mean with short-scale power in the same window; Sakhno \cite[Thm.~1]{Sakhno} exhibits the fourth-power taper factor in a classical periodogram variance. Theorem~\ref{th:local} combines a nonzero stress response with exact support and null-mode removal, retaining the covariance of overlapping carriers. The result is a witness in the prescribed arc, not an optimal local threshold.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}